\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{certificate}[theorem]{Certificate}
\newcommand{\pos}{\mathbb Z_{>0}}
\newcommand{\g}{\gcd}
\newcommand{\seqA}{A387757}
\newcommand{\seqB}{A387759}
\title[Two greedy sequences of Scott R. Shannon]{Which integers occur in two greedy sequences\\ of Scott R. Shannon?}
\author{Vaed Prasad}
\date{November 30, 2026}
\hypersetup{pdftitle={Which integers occur in two greedy sequences of Scott R. Shannon?},pdfauthor={Vaed Prasad}}
\begin{document}
\begin{abstract}
Scott R. Shannon conjectured that the OEIS sequence A387757 permutes the
positive integers and that A387759 contains every positive nonprime. We prove
the first conjecture and disprove the second. In A387757 a hypothetical omission
restricts which odd terms can precede even terms. Counting the remaining
possibilities contradicts an elementary lower bound for the number of primes.
In A387759 a prime power cannot be a strict local minimum. A certified prefix
of 477 terms then excludes \(529=23^2\) from the entire sequence. An explicit
infinite continuation verifies the extendability required by its definition.
\end{abstract}
\maketitle

\section{Two rules for choosing the next term}

In September 2025, Scott R. Shannon introduced the following two sequences of
distinct positive integers and asked which values they attain \cite{shana,shanb}.
The first begins \(1,3,5,2,4,7,\ldots\) and tests the most recent term. The
second begins \(1,4,9,10,21,20,\ldots\) and tests both of the preceding terms.

Write \(A=(a_n)_{n\ge1}\) for \seqA. Set \(a_1=1\) and \(a_2=3\). If the
last two terms are \(x,y\), choose the least unused \(v\in\pos\) satisfying
\[
 |v-y|\ge2,\qquad
 \begin{cases}
  \g(v,y)=1,&x<y,\\
  \g(v,y)>1,&x>y .
 \end{cases}
\]
There is always a choice. After an ascent one can take \(ky+1\) with \(k\)
arbitrarily large. After a descent \(y\ge2\), since \(1\) has already been
used, and arbitrarily large multiples of \(y\) are available.

Write \(B=(b_n)_{n\ge1}\) for \seqB. It is the lexicographically least infinite
sequence of distinct positive integers starting with \(1,4,9\) such that every
subsequent term \(v\), following \(x,y\), satisfies
\begin{equation}
 R(x,y,v):\qquad
 \g(v,\min(x,y))>1,\qquad \g(v,\max(x,y))=1 .
 \label{eq:rule}
\end{equation}
We call an infinite sequence with these seeds and properties \emph{admissible}.
The first application of \eqref{eq:rule} chooses the fourth term, as in
Shannon's displayed data. The least sequence chooses the least unused candidate
that admits an infinite continuation. We establish existence in
Section~\ref{sec:b}.

\begin{theorem}\label{thm:a}
The sequence \seqA\ is a permutation of \(\pos\).
\end{theorem}
\begin{theorem}\label{thm:b}
The sequence \seqB\ omits \(529\). In particular, it does not contain every
positive nonprime.
\end{theorem}

\section{Every positive integer occurs in \seqA}

Call \(a_i\) an \emph{ascent endpoint} if \(a_{i-1}<a_i\), and a
\emph{descent endpoint} if \(a_{i-1}>a_i\). An endpoint may be followed
by a step in either direction. Suppose \(m>0\) is missing. Since the terms
are distinct, \(a_i\to\infty\). Choose \(N\ge3\) so that \(a_i>m+1\) for all
\(i\ge N\). Then \(m\) is unused, at distance at least two from \(a_i\), and
smaller than the selected \(a_{i+1}\). The only way it can be excluded is
\begin{equation}
  i\ge N\quad\Longrightarrow\quad
  \begin{cases}
    \g(a_i,m)>1,& a_{i-1}<a_i,\\
    \g(a_i,m)=1,& a_{i-1}>a_i .
  \end{cases}\label{eq:sign}
\end{equation}

\begin{lemma}\label{lem:even}
Every omitted positive integer is even.
\end{lemma}
\begin{proof}
The primes dividing the terms are unbounded. Otherwise choose a prime \(q\)
above their bound. There are arbitrarily late ascents, since an infinite tail
of strict descents is impossible. At an ascent endpoint \(y>q+1\) with
successor greater than \(q\), the unused \(q\) would be eligible, a
contradiction.

Choose \(D>\max(m+5,a_1,\ldots,a_{N+2})\). Let \(z=a_t\) be the first term
divisible by \emph{any} prime exceeding \(D\), and fix such a divisor \(p\).
All earlier terms are free of every prime exceeding \(D\). We show that \(z=p\)
is a descent endpoint.

First suppose \(z\) ends a descent. If \(z>p\), trace its descending run
back to the peak \(u\) that starts it. This peak cannot be the first term,
since \(a_1=1\). It ends an ascent and \(u\ge z+2>p+1\). At \(u\), the
unused prime \(p\) was coprime to \(u\) and was far enough away. Thus the
first term after \(u\) was at most \(p\), inconsistent with the run ending
above \(p\). Since \(p\mid z\), this proves \(z=p\).

Now suppose \(z\) ends an ascent, and put \(y=a_{t-1}\). By
\eqref{eq:sign}, \(\g(z,m)>1\). If \(y\) ends a descent, then
\(\g(y,m)=1\), and the rule gives a prime \(r\mid\g(y,z)\). Since \(p\nmid y\)
we have \(r\ne p\), so \(pr\mid z\). The number \(pr\) is unused and eligible.
Indeed \(y\) and \(pr\) are distinct multiples of \(r\) and hence differ by
at least two. Minimality gives \(z=pr\), but both \(p\) and \(r\) are
coprime to \(m\).

If \(y\) ends an ascent, then \(z\) must be coprime to \(y\). The unused
prime \(p\) is eligible unless \(y=p-1\) or \(p+1\). When eligible it forces
\(z=p\), contradicting \(\g(z,m)>1\). In the exceptional cases \(y\) is
even and \(z\) is odd. Bertrand's postulate \cite{bertrand} gives a prime
\(p+2<r\le2(p+2)<3p\). This \(r>D\) is unused, coprime to \(y\), and at
distance at least two from \(y\). Thus \(z\le r<3p\). The only positive
odd multiple of \(p\) below \(3p\) is \(p\). This gives the same contradiction.

We have proved that \(p\) ends a descent. The next term must be a distinct
multiple of \(p\). The first possibility, \(2p\), is unused and is at
distance \(p\) from \(p\), so it is selected. The resulting ascent forces
\(\g(2p,m)>1\) by \eqref{eq:sign}. Since \(p>m\), we conclude \(2\mid m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:a}]
Keep the omitted \(m\) fixed. By Lemma~\ref{lem:even} every odd integer
occurs. Let \(r>m\) be prime. Then \(r\) is odd, and all its powers occur.
The large ones are descent endpoints by \eqref{eq:sign}. If any positive
multiple \(v\) of \(r\) were absent, take such a power with both it and its
successor greater than \(v+1\). Then \(v\) is an eligible smaller successor.
It follows that every missing integer has all its prime factors at most \(m\).
Write \(d=\pi(m)\), where \(\pi(x)\) counts primes at most \(x\). Unique
factorization bounds the number of missing integers up to \(Y\ge2\) by
\begin{equation}
 H(Y)=(1+\lfloor\log_2 Y\rfloor)^d . \label{eq:smooth}
\end{equation}
Indeed each of the \(d\) prime exponents lies between zero and
\(\lfloor\log_2 Y\rfloor\).

Every even \(a_i\) with \(i\ge N+1\) ends an ascent, since \(m\) is even.
Its predecessor is smaller and odd. If the predecessor were even it too
would end an ascent and the rule would require these even neighbors to be
coprime. Distinct such \(a_i\) have distinct predecessors. For integer
\(X>\max(m,a_1,\ldots,a_{N+1})\), a prime \(q\in(X,2X]\) occurs late, ends
a descent by \eqref{eq:sign}, and has a distinct multiple of \(q\) as its
successor. This successor is at least \(2q>2X\). Thus none of these primes
can be the predecessor of an even term up to \(2X\).

There are \(X\) even and \(X\) odd integers in \([1,2X]\). At least
\(X-H(2X)-N\) evens in this interval occur at indices \(i\ge N+1\).
Their odd predecessors must fit into at most \(X-(\pi(2X)-\pi(X))\) places.
Consequently
\begin{equation}
 \pi(2X)-\pi(X)\le N+H(2X). \label{eq:count}
\end{equation}
At \(X=2^{j-1}\) the right side is \(N+(1+j)^d\). Summing
\eqref{eq:count} from a fixed sufficiently large \(j\) through \(k\) gives
\(\pi(2^k)=O_m(k^{d+1})\).

For completeness, the middle binomial coefficient satisfies
\[
 \frac{4^n}{2n+1}\le {2n\choose n}\le (2n)^{\pi(2n)} .
\]
The lower bound follows from summing the \(2n+1\) coefficients. For the upper
bound each exponent of a prime \(p\) in \({2n\choose n}\) is
\(\sum_{\ell\ge1}(\lfloor 2n/p^\ell\rfloor-2\lfloor n/p^\ell\rfloor)\).
Each summand is at most one and vanishes for \(p^\ell>2n\), so the
contribution of each prime is at most \(2n\). Setting \(2n=2^k\) gives
\(k\pi(2^k)\ge 2^k-k-1\) for \(k\ge1\), contradicting the polynomial upper
bound. Thus every positive integer occurs, and the rule gives distinctness.
\end{proof}

\section{A missing square in \seqB}\label{sec:b}

For distinct \(u,v\), write \(L(u,v)\) if the smaller has a prime divisor
which does not divide the larger. This condition must hold for any consecutive
pair in an admissible sequence starting with positions \(2,3\) or later.
Indeed the next term shares a prime with the smaller and is coprime to the
larger by \eqref{eq:rule}. Shannon observed in the sequence entry that
prime powers on a downward step constrain the next step, and that no prime
can occur \cite{shanb}. We give the arguments used by the certificate.

\begin{lemma}\label{lem:valley}
In any admissible sequence a prime power at position \(j\ge3\) cannot be a
strict local minimum. No prime occurs in an admissible sequence.
\end{lemma}
\begin{proof}
Suppose four consecutive terms are \(x,p^e,y,z\) with \(e\ge1\) and
\(x,y>p^e\). By the rule \(p\mid y\). The next application of the rule gives
\(p\mid z\) and \(\g(y,z)=1\), a contradiction. For the second assertion,
if a prime \(p\) occurred beyond the three seeds, it would divide the
smaller of its two predecessors. Both predecessors are therefore at least
\(p\), and distinctness makes both strictly larger. The next term must be
a distinct positive multiple of \(p\), hence larger than \(p\) as well.
This would make \(p\) a strict local minimum.
\end{proof}

\begin{certificate}\label{cert}
There is an extendable prefix \(P\) of length \(477\) which is
lexicographically least among all extendable prefixes of that length.
Its maximum is \(963\), its last two terms are \(527,578\), and it contains
all \(429\) positive nonprimes smaller than \(529\) while omitting \(529\).
\end{certificate}
\begin{proof}
The following finite calculation specifies \(P\) from the three seeds.
Write \(U\) for the set of entries already chosen and let \(a,b\) be the
last two. Test \(v=1,\ldots,963\) in increasing order. Retain \(v\) only if
\begin{enumerate}
\item \(v\notin U\), \(R(a,b,v)\) and \(L(b,v)\).
\item if \(v<b\) is a prime power, there exists \(1\le w<v\) with
 \(w\notin U\), \(R(b,v,w)\) and \(L(v,w)\).
\end{enumerate}
Append the first retained candidate. Both tests are necessary for an infinite
extension. In the second test, the next term \(w\) must be smaller by
Lemma~\ref{lem:valley}, and its pair with \(v\) must itself allow a successor.
The upper limit \(963\) bounds this finite calculation only. Finding a
retained candidate within the limit tests every smaller positive integer.

Trial division in \texttt{verify\_prefix.py} checks that the \(477\) distinct
terms have maximum \(963\) and end in \(527,578\). All \(429\) positive
nonprimes below \(529\) occur, and \(529\) is absent. The list agrees with
Shannon's published table \cite{table}. The calculation starts from the
three seeds alone.

\noindent\begin{minipage}{\linewidth}
\begin{verbatim}
 P = [1,4,9]
 while len(P) < 477:
     a,b = last two elements of P
     for v = 1,...,963:
         if v in P or not R(a,b,v) or not L(b,v): continue
         if v < b and v has exactly one distinct prime factor:
             if no w in [1,v) outside P has R(b,v,w) and L(v,w):
                 continue
         append v to P and exit the for-loop
     if the loop appended no value: fail
\end{verbatim}
\end{minipage}\smallskip

It remains to certify the retained choices together. Append \(1023=31\cdot33\)
to \(P\). The smaller member of the preceding pair is \(527=17\cdot31\),
and \(\g(578,1023)=1\), so this step is valid. Starting with \(s=578,t=1023\),
append \(s(t+1)\) and replace \((s,t)\) by \((t,s(t+1))\) indefinitely.
Whenever \(2\le s<t\) are coprime, the new term exceeds \(t\), shares \(s\)
with the smaller term, and is coprime to \(t\). All added terms exceed the
prefix maximum. This gives one infinite admissible extension of \(P\).
At any position the tests excluded every smaller unused candidate relative
to the preceding prefix, while this extension certifies that the selected
one was possible. Induction gives the asserted lexicographic minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:b}]
The extension in Certificate~\ref{cert} gives an admissible sequence. Starting
with the empty prefix, repeatedly choose the least next value among prefixes
with an admissible infinite extension. This set of options is nonempty by
induction, and each constraint on the resulting sequence concerns only
finitely many terms. The resulting sequence is therefore admissible and
lexicographically least. By Certificate~\ref{cert} its first \(477\) terms
are \(P\).

After this prefix no term below \(529\) can occur. Every smaller nonprime
is used and Lemma~\ref{lem:valley} excludes primes. If \(529\) appeared
later, its predecessor and successor would both be larger. This also holds at
position \(478\), whose predecessor is \(578\). The resulting strict local
minimum \(23^2\) contradicts Lemma~\ref{lem:valley}.
\end{proof}

\section*{Verification and contributions}
The Lean 4 proofs establish the positive-indexed bijection for \seqA\ and the
failure of the proposed image equality for \seqB\ \cite{leana,leanb}.
The companion repository contains the formalization and the prefix verifier
\cite{repo}.
Sudharsan Rajendiran is credited on the formal statements. Vaed Prasad
directed the project. OpenAI Codex developed the mathematical arguments,
wrote and checked the Lean proofs, and drafted this manuscript.

\end{document}